\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Quadratic stability of the Ky Fan inequality in the planar Fock space},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Bin}{Bin}
\newcommand{\CC}{\mathbb C}
\newcommand{\dA}{\,dA}
\newcommand{\innerp}[2]{\langle #1,#2\rangle}
\newcommand{\angavg}[1]{\left\langle #1\right\rangle_{\theta}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\sdiff}{\mathbin{\triangle}}
\newcommand{\Ampl}{\mathcal A}
\newcommand{\projs}{\mathcal P_N}
\newcommand{\defic}{\mathcal D}

\title{Quadratic stability of the Ky Fan inequality\\ in the planar Fock space}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a measurable planar set of prescribed area, the sum of the first
\(N\) eigenvalues of its Fock space Toeplitz operator is maximal on a disk.
We prove that for every \(N\ge 2\) the deficit controls the square of the
Fraenkel asymmetry. This characterizes all maximizing sets, and the
exponent is optimal. We also control the distance of the corresponding
spectral subspace from the space of polynomials of degree less than \(N\),
with the same translation as for the set. The proof uses spectral
majorization at finite amplifier gain to recover the order of contact
of a limiting Husimi function with its maximum. After optimization over
sets, strict log-concavity of the Poisson weights gives a positive second
variation of the deficit transverse to translations.
\end{abstract}

\section{Introduction}

How much of the mass of \(N\) orthonormal entire functions can be
concentrated on a set of given area? In the planar Fock space the
optimal value is attained by the first \(N\) monomials on a disk.
We show that near attainment forces both the set and the span of the
functions to be close to this configuration, up to a common translation.

Let \(dA\) be Lebesgue measure on \(\CC\) and let \(H=F^2(\CC)\) consist
of the entire functions for which
\[
  \|f\|_H^2=\int_{\CC}|f(z)|^2 e^{-\pi|z|^2}\dA(z)<\infty .
\]
For a measurable set \(E\subset\CC\) of finite area, write
\(T_E f=\Pi_H(\mathbf 1_E f)\), where \(\Pi_H\) is the orthogonal
projection of the weighted \(L^2\) space onto \(H\).
The operator \(T_E\) is positive and of trace class. Denote its
eigenvalues, counted with multiplicity, by
\(\lambda_1(T_E)\ge\lambda_2(T_E)\ge\cdots\). Put
\[
  K_N(E)=\sum_{j=1}^N\lambda_j(T_E),\qquad
  D_s=\{z\in\CC:\pi |z|^2<s\}.
\]
For \(|E|=s>0\) the Fraenkel asymmetry is
\[
  \alpha_s(E)=\frac{1}{s}\inf_{a\in\CC}|E\sdiff(a+D_s)|,
\]
where \(\sdiff\) denotes symmetric difference.

\begin{theorem}\label{thm:main}
For every integer \(N\ge 2\) and every \(s>0\) there is a constant
\(c(N,s)>0\) such that every measurable set \(E\subset\CC\) of area \(s\)
satisfies
\begin{equation}\label{eq:main}
  K_N(D_s)-K_N(E)\ge c(N,s)\alpha_s(E)^2 .
\end{equation}
One has \(K_N(E)=K_N(D_s)\) if and only if \(E\) agrees almost
everywhere with a translate of \(D_s\). For each fixed \(N,s\), no
exponent smaller than \(2\) can replace \(2\) in \eqref{eq:main}
with a positive constant.
\end{theorem}

For \(N=1\), Nicola and Tilli \cite{NT} proved the Faber--Krahn
inequality for the Gaussian short-time Fourier transform and
characterized the extremizers. G\'omez, Guerra, Ramos and Tilli
\cite{GGRT} proved the corresponding quantitative stability theorem.
At higher rank, even the second eigenvalue by itself has a different
extremal behavior. Among circularly symmetric sets of fixed area its
maximum occurs on an annulus, whereas every initial sum of eigenvalues
is uniquely maximized in that class by the disk
\cite{NRTradial}. Nicola, Riccardi and Tilli \cite{NRTexistence}
subsequently proved existence of maximizers without a symmetry
assumption, establishing compactness of maximizing orthonormal systems
modulo translations.

Abreu \cite[Theorem~1]{Abreu} proved the disk inequality for general
measurable sets by applying Husimi majorization to a variational
formula for \(K_N\). The characterization of maximizing sets was left
open in \cite[Remark~1]{Abreu} and is discussed in
\cite[Section~8.3]{Ramos}. For the weighted sum
\(\lambda_1(T_E)+\delta\lambda_2(T_E)\), Zhang
\cite[Theorem~1.3]{Zhang} proved uniqueness up to translation for
sufficiently small positive \(\delta\) depending on the area.
Theorem~\ref{thm:main} resolves the equality question for every
unweighted initial sum and gives the optimal power of the asymmetry.

\subsection{Stability of the set and the subspace}
For each \(m\ge1\) let \(\mathcal P_m\) be the family of rank-\(m\)
orthogonal projections on \(H\).
For \(P\in\projs\) with range spanned by an orthonormal system
\(f_1,\ldots,f_N\), its Husimi function is
\[
  Q_P(z)=e^{-\pi|z|^2}\sum_{j=1}^N |f_j(z)|^2.
\]
Let \(P_0\) project onto the polynomials of degree less than \(N\), and set
\[
  P_a=W_aP_0W_a^*,\qquad
  (W_a f)(z)=e^{\pi\bar a z-\pi |a|^2/2}f(z-a).
\]
We write \(\|\cdot\|_{\HS}\) for the Hilbert--Schmidt norm. The
following estimate gives a single center for the two approximations.

\begin{theorem}\label{thm:joint}
Fix \(N\ge2\) and \(s>0\). There is \(c_*(N,s)>0\) such that for every
\(P\in\projs\) and every measurable \(E\) of area \(s\) there exists
\(a\in\CC\) for which
\begin{equation}\label{eq:joint}
  K_N(D_s)-\int_E Q_P\dA
  \ge c_*(N,s)\left(\|P-P_a\|_{\HS}^2
       +\frac{|E\sdiff(a+D_s)|^2}{s^2}\right).
\end{equation}
\end{theorem}

By the Ky Fan variational principle recalled in Section~\ref{sec:fock},
\(K_N(E)\) is the maximum of \(\int_E Q_P\dA\) over \(P\in\projs\).
Thus \eqref{eq:joint} applies
to every choice of a leading spectral subspace, even at a multiple
eigenvalue.

\subsection{Outline of the proof}
The concentration deficit concerns a single area \(s\). To recover
information at much smaller scales, in Section~\ref{sec:amplifier}
we insert a Gaussian amplifier of fixed gain \(g>1\) into the
concentration inequality. The deficit then bounds a sum of spectral
deficits with strictly positive Poisson weights. Along a maximizing
sequence this determines the entire limiting spectrum of the
amplified projection for each \(g\). A uniform variance estimate lets
us pass from these spectra to integrals of \((Q_P-b)_+^2\) for levels
\(b\) close to one.

Section~\ref{sec:compact} identifies the limiting subspace from
these high levels. For \(P_0\) the area where \(Q_{P_0}>1-\epsilon\)
is of order \(\epsilon^{1/N}\). If a limiting Husimi function has
contact of order \(2m\) with one at a point, translating that point
to the origin gives an operator fixing precisely the first \(m\)
consecutive monomials starting with the constant. Unless that operator
is a translate of \(P_0\), the area near the point is at most of order
\(\epsilon^{1/(N-1)}\). A finite covering argument forces one translated
limit to account for the full rank.

In Sections~\ref{sec:local} and~\ref{sec:sets} we center the
projection near \(P_0\) and maximize over sets. The boundary displacement
contributes a positive term to the concentration, competing with the
loss from varying the projection on the fixed disk. In
Section~\ref{sec:gap} we compare these terms separately in each
angular frequency. The first frequency
corresponds to translations. In all higher frequencies a strict
inequality for Poisson weights gives a uniform gap. A level set
estimate then controls the loss for the original measurable set.
The compactness step makes the global constant nonexplicit.

\section{Coherent states and the disk}\label{sec:fock}

We take the inner product linear in the first variable. Angular
Parseval applied to the Taylor series, followed by radial integration,
gives the orthonormal basis \(e_j(z)=(\sqrt\pi z)^j/\sqrt{j!}\),
\(j\ge0\). The normalized reproducing kernels are
\[
  k_z(w)=e^{\pi\bar z w-\pi |z|^2/2}
    =e^{-\pi |z|^2/2}\sum_{j\ge0}\overline{e_j(z)}e_j(w).
\]
In particular \(\|k_z\|_H=1\) and
\(\innerp{f}{k_z}=e^{-\pi |z|^2/2}f(z)\). For a bounded operator \(X\)
put \(Q_X(z)=\innerp{Xk_z}{k_z}\). This agrees with the preceding definition
for projections. The resolution of the identity
\begin{equation}\label{eq:resolution}
  \int_{\CC}|\innerp{f}{k_z}|^2\dA(z)=\|f\|_H^2
\end{equation}
implies \(\int_{\CC}Q_X\dA=\Tr X\) for positive trace class \(X\),
by spectral expansion and Tonelli's theorem. For
\(R_z f=\innerp{f}{k_z}k_z\) we have
\[
  T_E=\int_E R_z\dA(z),\qquad 0\le T_E\le I,\qquad \Tr T_E=|E|.
\]
Indeed, \(z\mapsto R_z\) is continuous in trace norm with norm one,
and the integral gives the defining quadratic form of \(T_E\).
We denote the trace and operator norms by \(\|\cdot\|_1\) and
\(\|\cdot\|\), respectively.

For a positive trace class operator \(X\), index its decreasing list
of eigenvalues from zero, writing \(x_0\ge x_1\ge\cdots\) and appending
zeros in the finite rank case. Write \(S_m(X)=\sum_{i=0}^{m-1}x_i\)
and \(S_0(X)=0\). We shall use
\begin{equation}\label{eq:fan}
  S_m(X)=\max_{P\in\mathcal P_m}\Tr(PX),\qquad
  K_N(E)=\max_{P\in\projs}\int_E Q_P\dA .
\end{equation}
In fact, for \(0\le Y\le I\) with \(\Tr Y\le m\), its diagonal
entries \(w_i\) on the listed eigenvectors lie in \([0,1]\) and
sum to at most \(m\). Consequently
\[
  S_m(X)-\Tr(YX)
  =\sum_{i<m}(1-w_i)x_i-\sum_{i\ge m}w_ix_i
  \ge x_{m-1}\Bigl(m-\sum_i w_i\Bigr)\ge0 .
\]
The first \(m\) eigenvectors give an attaining projection. Applying
this to \(T_E\) proves \eqref{eq:fan}.

We use the area coordinate \(t=\pi|z|^2\) and the angle
\(\theta=\arg z\), so \(dA=dt\,d\theta/(2\pi)\). Denote angular
average by \(\angavg{\cdot}\). Define
\begin{equation}\label{eq:poisson}
  q_j(t)=e^{-t}\frac{t^j}{j!},\qquad
  L_j(u)=\int_0^u q_j(t)\,dt=1-\sum_{i=0}^j q_i(u).
\end{equation}
The last identity follows by differentiation and evaluation at zero. Angular integration
diagonalizes \(T_{D_u}\) in the monomial basis with entries \(L_j(u)\).
For \(u>0\) they decrease strictly to zero, with
\(L_j(u)-L_{j+1}(u)=q_{j+1}(u)\). Thus
\begin{equation}\label{eq:disk}
  Q_{P_0}(z)=p(t):=\sum_{j=0}^{N-1}q_j(t),\qquad
  p'(t)=-q_{N-1}(t).
\end{equation}
We write the optimal value on the disk as
\[
  M:=K_N(D_s)=\sum_{j<N}L_j(s)=\int_0^s p(t)\,dt .
\]
Throughout, monomial indices are nonnegative.

The Weyl translations \(W_a\) are unitary by a change of variables,
with inverse \(W_{-a}\). Direct substitution shows that \(W_aW_b\)
equals \(W_{a+b}\) up to a scalar of modulus one and \(W_a k_z\) equals
\(k_{z+a}\) up to such a scalar. Hence
\begin{equation}\label{eq:covariance}
  Q_{W_aXW_a^*}(z)=Q_X(z-a),\qquad
  W_aT_EW_a^*=T_{a+E}.
\end{equation}
In particular, simultaneous translation of \(P\) and \(E\) preserves
\(\defic(P,E):=M-\int_E Q_P\dA\).

\section{Spectral information at fixed gain}\label{sec:amplifier}

The two comparisons below are the amplifier majorization of
De Palma, Trevisan and Giovannetti \cite{DPTG} and the concentration
form of De Palma's Husimi majorization \cite{DP}. We give proofs in
our normalization to keep track of the gain. Applying the two
comparisons in succession on a dilated set will give a remainder in
the disk inequality.

For \(g\ge1\) put \(h=1-g^{-1}\). For positive trace class \(X\)
define the amplifier by
\begin{equation}\label{eq:kraus}
  \Ampl_g(X)=\sum_{n\ge0}C_nXC_n^*,\qquad
  C_ne_j=\binom{j+n}{n}^{1/2}g^{-(j+1)/2}h^{n/2}e_{j+n},
\end{equation}
with \(0^0=1\). For each \(j\) the squared weights sum over \(n\)
to one by the power series of \((1-h)^{-j-1}\).
Thus \(\sum_n C_n^*C_n=I\) strongly. Expanding \(X\) in eigenvectors
shows that the traces of the summands in \eqref{eq:kraus} sum to
\(\Tr X\). Positivity gives trace norm convergence and preservation
of the trace.

The kernel series yields
\[
  C_n^*k_z=g^{-1/2}e^{-\pi h |z|^2/2}
      \frac{(\sqrt{\pi h}\,\bar z)^n}{\sqrt{n!}}\,k_{z/\sqrt g}.
\]
Putting \(B=g\Ampl_g(X)\) and summing the exponential series gives
\begin{align}
  \innerp{Bk_z}{k_w}
    &=e^{-\pi h(|z|^2+|w|^2)/2+\pi h\bar z w}
      \innerp{Xk_{z/\sqrt g}}{k_{w/\sqrt g}},\label{eq:kernel}\\
  Q_B(z)&=Q_X(z/\sqrt g).\label{eq:dilation}
\end{align}

\begin{lemma}[Amplifier comparison]\label{lem:amplifier}
For a positive trace class operator \(X\) with ordered eigenvalues
\(x_j\), define \(X^\downarrow e_j=x_j e_j\). Then \(\Ampl_g(X^\downarrow)\)
is diagonal with nonincreasing entries
\[
  d_i(g)=g^{-1}\sum_{j=0}^i\binom{i}{j} g^{-j}(1-g^{-1})^{i-j}x_j .
\]
For every \(m\ge1\) one has
\begin{equation}\label{eq:maj}
  S_m(\Ampl_g(X))\le S_m(\Ampl_g(X^\downarrow))=\sum_{i<m}d_i(g).
\end{equation}
\end{lemma}

\begin{proof}
The diagonal formula follows from \eqref{eq:kraus}. In probabilistic
terms, \(gd_i(g)=\mathbb E x_J\) for \(J\sim\Bin(i,1/g)\).
Adding one independent trial can only decrease this expectation.

Set \(g=e^\tau\) and let \(Y(\tau)\) be the compression of
\(\Ampl_{e^\tau}(X)\) to the first \(d\) monomials. On this space let
\(Ue_i=\sqrt{i+1}\,e_{i+1}\) for \(i<d-1\), \(Ue_{d-1}=0\), and
\(De_i=(i+1)e_i\). We claim
\begin{equation}\label{eq:flow}
  Y'=UYU^*-\tfrac12(DY+YD).
\end{equation}
Indeed, writing \(X_{ij}=\innerp{Xe_j}{e_i}\) and similarly for \(Y\),
we obtain
\[
  e^{((i+j)/2+1)\tau}Y_{ij}=
   \sum_{n=0}^{\min(i,j)}
   \sqrt{\binom{i}{n}\binom{j}{n}}(e^\tau-1)^n X_{i-n,j-n}.
\]
Differentiating the sum and using
\(n\binom{i}{n}=i\binom{i-1}{n-1}\) in both indices gives the entry
\(\sqrt{ij}\,Y_{i-1,j-1}\) after division by the exponential,
with value zero if \(ij=0\). This proves \eqref{eq:flow}.

For \(1\le m\le d\), the function \(F_m(\tau)=S_m(Y(\tau))\) is
locally Lipschitz by \eqref{eq:fan}. At a point of differentiability
choose an ordered orthonormal eigenbasis \(v_i\) of \(Y\), with
eigenvalues \(y_i\), and let \(\Pi\) project onto the first \(m\)
vectors. Keeping \(\Pi\) fixed gives a differentiable lower bound
\(\Tr(\Pi Y(\cdot))\) touching \(F_m\) at that point. Therefore
\[
  F_m'=\Tr(\Pi Y')
    =\sum_{i=0}^{d-1} y_i
       \bigl(\|\Pi Uv_i\|_H^2-\mathbf 1_{\{i<m\}}\innerp{Dv_i}{v_i}\bigr).
\]
Since \(U^*U\le D\), the coefficients of \(y_i\) are nonpositive
for \(i<m\) and nonnegative for \(i\ge m\). Replacing all \(y_i\)
by \(y_{m-1}\) gives an upper bound. The sum of the coefficients is
\(\Tr(\Pi(UU^*-D))=-m\). Hence, with \(F_0=0\),
\[
  F_m'\le -m(F_m-F_{m-1})\quad\text{almost everywhere}.
\]
For the diagonal input, \(G_m(\tau)=\sum_{i<m}d_i(e^\tau)\)
satisfies equality by summing \eqref{eq:flow} along the diagonal.
At zero \(F_m(0)\le G_m(0)\) by \eqref{eq:fan}. Now integrate
\[
  \bigl(e^{m\tau}(F_m-G_m)\bigr)'
  \le m e^{m\tau}(F_{m-1}-G_{m-1})
\]
and induct on \(m\) to conclude \(F_m\le G_m\).
For fixed \(\tau\) the compressions converge in trace norm as
\(d\to\infty\), by finite rank approximation. The conclusion follows
from \eqref{eq:fan}.
\end{proof}

\begin{lemma}[Concentration]\label{lem:concentration}
For \(X\ge0\) of trace class and \(|E|=u>0\) finite,
\begin{equation}\label{eq:concentration}
  \int_E Q_X\dA\le\sum_{j\ge0}x_jL_j(u)
     =\int_{D_u}Q_{X^\downarrow}\dA .
\end{equation}
\end{lemma}

\begin{proof}
Set \(m=\lceil gu\rceil\). By \eqref{eq:dilation} and the variational
bound for positive contractions of trace at most \(m\),
\[
  \int_E Q_X\dA
  =\Tr\bigl(T_{\sqrt g E}\Ampl_g(X)\bigr)
  \le S_m(\Ampl_g(X))\le \sum_{i<m}d_i(g).
\]
The coefficient of \(x_j\) in the last sum is
\(\Pr\{\Bin(m,1/g)>j\}\), as is seen by summing over the trial
\(i+1\) of the \((j+1)\)-st success. Since \(m/g\to u\), for each
fixed \(\ell\) the probability of exactly \(\ell\) successes tends to
\(e^{-u}u^\ell/\ell!\). Thus the coefficient tends to \(L_j(u)\)
by \eqref{eq:poisson}.
As \(\sum_jx_j<\infty\), dominated convergence proves the inequality.
The last identity follows from the diagonalization of \(T_{D_u}\).
\end{proof}

For \(P\in\projs\) one has \(P^\downarrow=P_0\), so
Lemma~\ref{lem:concentration} gives \(\defic(P,E)\ge0\) for
\(|E|=s\). Applying the same lemma to an amplified input gives more.

\begin{proposition}\label{prop:fixed}
For \(g>1\), \(P\in\projs\) and \(|E|=s\),
\begin{equation}\label{eq:fixed}
  \defic(P,E)\ge
  \sum_{m\ge1} q_m(gs)
  \bigl[S_m(\Ampl_g(P_0))-S_m(\Ampl_g(P))\bigr]\ge0 .
\end{equation}
If \(\defic(P^{(n)},E_n)\to0\) for such pairs, then at each fixed \(g>1\)
the ordered eigenvalue lists of \(\Ampl_g(P^{(n)})\) converge in \(\ell^1\)
to that of \(\Ampl_g(P_0)\).
\end{proposition}

\begin{proof}
Write \(\mu_i,\nu_i\) for the eigenvalues of \(\Ampl_g(P),\Ampl_g(P_0)\),
respectively. By \eqref{eq:dilation} and \eqref{eq:concentration},
\[
  \int_E Q_P\dA=\int_{\sqrt g E}Q_{\Ampl_g(P)}\dA
     \le\sum_i\mu_i L_i(gs).
\]
For \(P_0,D_s\) there is equality since \(\Ampl_g(P_0)\) is diagonal
in decreasing order and \(\sqrt g D_s=D_{gs}\). Thus
\(M=\sum_i\nu_i L_i(gs)\). Expanding each sum by Tonelli with
\(L_i(gs)=\sum_{m>i}q_m(gs)\) gives \eqref{eq:fixed} by subtraction.
Each bracket is nonnegative by \eqref{eq:maj}.

Every \(q_m(gs)\) is strictly positive. Consequently each partial
sum converges along the given sequence, and taking differences gives
entrywise convergence \(\mu_i^{(n)}\to\nu_i\). Both lists have sum
\(N\), so for any \(m\),
\[
  \sum_i|\mu_i^{(n)}-\nu_i|
  \le \sum_{i<m}|\mu_i^{(n)}-\nu_i|
     +2N-\sum_{i<m}(\mu_i^{(n)}+\nu_i).
\]
The upper limit is at most \(2\sum_{i\ge m}\nu_i\), which tends to
zero as \(m\to\infty\).
\end{proof}

\section{Identification of the limiting subspace}\label{sec:compact}

To detect the behavior of \(Q_P\) near one, set
\(\phi_b(v)=(v-b)_+^2\) for \(0<b<1\), where \(x_+=\max(x,0)\).
We first compare its integral with a spectral trace uniformly over
all projections of the prescribed rank.

\begin{lemma}\label{lem:variance}
If \(P\in\projs\), \(g>1\) and \(B=g\Ampl_g(P)\), then
\begin{equation}\label{eq:variance}
  0\le \frac{1}{g}\Tr\phi_b(B)-\int_{\CC}\phi_b(Q_P)\dA
       \le \frac{N}{g-1}.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:amplifier} with \(m=1\) gives \(0\le B\le I\).
Convexity and the \(2\)-Lipschitz bound on \(\phi_b'\) imply
\[
  0\le\phi_b(v)-\phi_b(u)-\phi_b'(u)(v-u)\le(v-u)^2 .
\]
Integrate in \(v\) against the spectral measure of \(B\) at \(k_z\)
with \(u=Q_B(z)\). The linear term vanishes, and we get
\[
  0\le Q_{\phi_b(B)}(z)-\phi_b(Q_B(z))
    \le Q_{B^2}(z)-Q_B(z)^2.
\]
All terms are integrable since \(\phi_b(v)\le v\) on \([0,1]\).
Integrating in \(z\), dividing by \(g\) and using \eqref{eq:dilation}
bounds the difference in \eqref{eq:variance} by
\(g^{-1}\Tr B^2-\int_{\CC}Q_P^2\dA\).

Put \(f(z)=Q_P(z/\sqrt g)\) and \(h=1-g^{-1}\).
By \eqref{eq:resolution}, \eqref{eq:kernel} and Cauchy--Schwarz for
the positive form of \(P\),
\begin{align*}
  \Tr B^2
   &=\iint_{\CC^2}|\innerp{Bk_z}{k_w}|^2\dA(z)\dA(w)\\
   &\le\iint_{\CC^2} e^{-\pi h|z-w|^2} f(z)f(w)\dA(z)\dA(w)
    \le h^{-1}\int_{\CC}f^2\dA .
\end{align*}
The last step uses \(2f(z)f(w)\le f(z)^2+f(w)^2\) and the Gaussian
integral. Since \(\int_{\CC}f^2\dA=g\int_{\CC}Q_P^2\dA\) and
\(\int_{\CC}Q_P^2\dA\le N\), the bound is
\((h^{-1}-1)N=N/(g-1)\).
\end{proof}

Define the distance to the orbit of the monomial projection by
\[
  \delta(P)=\inf_{a\in\CC}\|P-P_a\|_{\HS}.
\]

\begin{proposition}\label{prop:compact}
If \(P^{(n)}\in\projs\), \(|E_n|=s\) and \(\defic(P^{(n)},E_n)\to0\), then
\(\delta(P^{(n)})\to0\).
\end{proposition}

\begin{proof}
We first show that for every \(0<b<1\),
\begin{equation}\label{eq:density}
  \int_{\CC}\phi_b(Q_{P^{(n)}})\dA
    \longrightarrow\int_{\CC}\phi_b(Q_{P_0})\dA .
\end{equation}
Indeed, fix \(g>1\). With the eigenvalue notation of
Proposition~\ref{prop:fixed}, the bound \(|\phi_b'|\le2\) on \([0,1]\)
gives
\[
  \frac1g\left|\Tr\phi_b(g\Ampl_g(P^{(n)}))-\Tr\phi_b(g\Ampl_g(P_0))\right|
   \le 2\sum_i|\mu_i^{(n)}-\nu_i|\longrightarrow0.
\]
By Lemma~\ref{lem:variance} the upper limit of the absolute difference
in \eqref{eq:density} is at most \(2N/(g-1)\). We can now send
\(g\to\infty\).

The disk density has a high order of contact with one at the origin.
Indeed \eqref{eq:disk} gives
\(1-p(t)=\int_0^t q_{N-1}(v)\,dv\le t^N/N!\). Integrating on the disk
where \(t<(N!\epsilon/2)^{1/N}\) yields
\begin{equation}\label{eq:peaklower}
  \int_{\CC}\phi_{1-\epsilon}(Q_{P_0})\dA
    \ge \tfrac14\epsilon^2(N!\epsilon/2)^{1/N}
       \qquad(0<\epsilon<1/4).
\end{equation}

\smallskip
\noindent\emph{Localization of the high levels.}
Start with any subsequence. The functions \(Q_{P^{(n)}}\) are uniformly
Lipschitz. In fact \(|\innerp{k_z}{k_w}|=e^{-\pi|z-w|^2/2}\), so after
adjusting a phase the two vectors are at distance at most
\(\sqrt\pi|z-w|\). The quadratic form changes by at most twice that
distance. Choose \(r>0\) with \(2\sqrt\pi r<1/4\). In
\(\{Q_{P^{(n)}}>3/4\}\) select a maximal family of points \(z_{n,l}\)
at mutual distances at least \(2r\). The open balls of radius \(r\)
are disjoint and \(Q_{P^{(n)}}>1/2\) there. Since \(\int_{\CC}Q_{P^{(n)}}\dA=N\),
successive selection stops after at most \(2N/(\pi r^2)\) points.
The closed balls of radius \(2r\) cover the high level set.
Equations \eqref{eq:density} and \eqref{eq:peaklower} ensure that
this set is nonempty for large \(n\).

Pass to a further subsequence on which the number of centers is a
constant \(J\) and, for \(1\le l\le J\),
\[
  Z_{n,l}:=W_{-z_{n,l}}P^{(n)}W_{z_{n,l}}\longrightarrow X_l
       \quad\text{in the weak operator topology}.
\]
This follows by diagonal extraction on matrix coefficients in the
countable basis and the uniform operator norm bound. Each \(X_l\)
is a positive contraction of trace at most \(N\), by passage to the
limit in finite diagonal sums. Put \(K=\{z:|z|\le2r\}\).
The covering, \eqref{eq:covariance} and bounded convergence on \(K\)
give, for \(0<\epsilon<1/4\),
\begin{align}
  \int_{\CC}\phi_{1-\epsilon}(Q_{P_0})\dA
   &\le\sum_{l=1}^J\int_K\phi_{1-\epsilon}(Q_{X_l})\dA \notag\\
   &\le\epsilon^2\sum_{l=1}^J
      |\{z\in K:Q_{X_l}(z)>1-\epsilon\}| .\label{eq:cover}
\end{align}
Indeed, before taking the limit in \eqref{eq:density}, the integrand
vanishes outside the cover, and overlaps only increase the sum.
Weak operator convergence gives pointwise convergence of the translated
densities at every \(z\), so the same subsequence works for all levels.

\smallskip
\noindent\emph{Order of contact.}
Suppose \(0\le X\le I\), \(\Tr X\le N\) and \(Q_X(w)=1\).
Set \(Y=W_{-w}XW_w\) and \(F=(I-Y)^{1/2}\). Then \(Fe_0=0\).
There is a first \(m\ge1\) with \(Fe_m\ne0\), and \(m\le N\)
because \(Y\) fixes all preceding basis vectors. We have
\begin{equation}\label{eq:contact}
  1-Q_X(w+z)=\|Fk_z\|_H^2
   =e^{-\pi |z|^2}\left\|
      \frac{(\sqrt\pi\,\bar z)^m}{\sqrt{m!}}Fe_m
       +O_H(|z|^{m+1})\right\|_H^2 .
\end{equation}
Here the norm of the tail before applying \(F\) is bounded by
\((\sum_{j>m}(\pi|z|^2)^j/j!)^{1/2}\). Thus the left side is bounded
above and below by positive multiples of \(|z|^{2m}\) near zero.
Such points \(w\) are isolated, and by continuity only finitely many
lie in \(K\). If \(m=N\), the first \(N\) fixed vectors exhaust the
trace bound. All remaining diagonal entries of \(Y\) vanish, so
positivity gives \(Ye_j=0\) for \(j\ge N\). Hence \(X=P_w\).

If none of the \(X_l\) is a translate of \(P_0\), all the orders \(m\)
in \eqref{eq:contact} are at most \(N-1\). Near each contact point the
set where \(Q_{X_l}>1-\epsilon\) lies in a disk of radius at most
\(C\epsilon^{1/(2m)}\). On the compact complement in \(K\) of these
neighborhoods the maximum is strictly less than one. The sum of areas
in \eqref{eq:cover} is therefore \(O(\epsilon^{1/(N-1)})\).
This contradicts \eqref{eq:peaklower} as \(\epsilon\downarrow0\).

Thus \(X_l=P_w\) for some \(l,w\). Weak convergence tested against
the finite rank projection \(P_w\) gives
\[
  \|P^{(n)}-P_{z_{n,l}+w}\|_{\HS}^2
   =\|Z_{n,l}-P_w\|_{\HS}^2
   =2N-2\Tr(Z_{n,l}P_w)\longrightarrow0.
\]
Every subsequence admits such a further subsequence, proving the claim.
\end{proof}

\section{Centering and variation of the projection}\label{sec:local}

We now fix \(N,s\) and work near the orbit of \(P_0\). All constants
in the local estimates depend only on \(N,s\). We shall compare the
loss on the fixed disk with the gain obtained by choosing the best
set for a nearby projection.

\begin{lemma}\label{lem:center}
For \(\delta(P)<1/2\), a simultaneous translation of \(P,E\)
puts the projection in the position
\begin{equation}\label{eq:center}
  \|P-P_0\|_{\HS}=\delta(P),\qquad \innerp{Pe_{N-1}}{e_N}=0 .
\end{equation}
\end{lemma}

\begin{proof}
Minimizing the squared distance is equivalent to maximizing
\(\Tr(PP_a)=\sum_{j<N}\innerp{PW_ae_j}{W_ae_j}\).
This is continuous and tends to zero as \(|a|\to\infty\). Indeed
\(W_ae_j\) is norm continuous in \(a\) by Gaussian domination on
bounded parameter sets. Its inner product with \(e_i\) is a polynomial
in \(a,\bar a\) times \(e^{-\pi |a|^2/2}\), as follows by taking a
Taylor coefficient. Density and unitarity give weak convergence to
zero, and \(P\) has finite rank. The supremum
\(N-\delta(P)^2/2\) is positive, so it is attained at some \(a_*\).
Replace \(P,E\) by \(W_{-a_*}PW_{a_*},E-a_*\). The maximum now
occurs at zero.

For \(v\in\CC\) and \(u\) real, differentiation in \(H\) gives
\[
  \left.\frac{d}{du}W_{uv}e_j\right|_{u=0}
    =\sqrt\pi\bigl(\bar v\sqrt{j+1}\,e_{j+1}-v\sqrt j\,e_{j-1}\bigr)
\]
with the lower term omitted for \(j=0\). Gaussian domination justifies
this derivative as well. In the derivative of \(\Tr(PP_{uv})\) at
zero the terms from adjacent indices cancel by self-adjointness.
The remaining identity is
\[
  2\sqrt{\pi N}\operatorname{Re}\bigl(\bar v\innerp{Pe_N}{e_{N-1}}\bigr)=0
  \qquad(v\in\CC),
\]
which proves \eqref{eq:center}.
\end{proof}

From now on take \(P\) centered as in \eqref{eq:center}. Relative to
\(V\oplus V^\perp\), where \(V=P_0H\), write
\[
  P=\begin{pmatrix} I-A& X^*\\ X&C\end{pmatrix},\qquad
  x_{mj}=\innerp{Xe_j}{e_m}\quad(j<N\le m),\qquad \rho=\|X\|_{\HS}.
\]
In particular \(x_{N,N-1}=0\). Since \(\|P-P_0\|\le\delta(P)<1/2\),
we have \(0\le A,C\le I/2\). The projection equation gives
\[
  A-A^2=X^*X,\qquad C-C^2=XX^* .
\]
Thus \(\Tr A,\Tr C\le 2\rho^2\), and bounding the traces of the
squares by the squares of the traces gives
\begin{equation}\label{eq:block}
  \|A-X^*X\|_1+\|C-XX^*\|_1\le 8\rho^4,\qquad
  \rho^2\le\delta(P)^2=2\Tr A\le4\rho^2 .
\end{equation}
Here the distance identity follows from \(\Tr(PP_0)=N-\Tr A\).
Taking the trace against the diagonal operator \(T_{D_s}\) yields
\begin{equation}\label{eq:fixedloss}
  M-\int_{D_s} Q_P\dA
    =\sum_{j<N\le m}\bigl(L_j(s)-L_m(s)\bigr)|x_{mj}|^2+O(\rho^4).
\end{equation}

Let \(R=\left(\begin{smallmatrix}0&X^*\\X&0\end{smallmatrix}\right)\)
and \(f=Q_R\). Using \(t,\theta\) also as arguments of Husimi
functions, we have uniformly on the plane
\begin{equation}\label{eq:linear}
  Q_P(t,\theta)=p(t)+f(t,\theta)+O(\rho^2),\qquad f(t,\theta)=O(\rho).
\end{equation}
Indeed, \(\|R\|\le\rho\) and the two diagonal corrections have norm
at most \(2\rho^2\). On \(s/2\le t\le3s/2\) the same estimates hold
for the \(t\)-derivatives of the error and of \(f\), respectively.
The kernel and its radial \(t\)-derivative are bounded in \(H\) on
this annulus, by uniform convergence of the kernel series and its
termwise derivative.

Abbreviate \(q_j=q_j(s)\), and let
\(J_k=\{j:0\le j<N\le j+k\}\) for \(k\ge1\). On the circle \(t=s\)
the kernel expansion gives
\begin{equation}\label{eq:fourier}
  f(s,\theta)=2\operatorname{Re}\sum_{k\ge1} b_k e^{ik\theta},
  \qquad b_k=\sum_{j\in J_k}\sqrt{q_jq_{j+k}}\,x_{j+k,j}.
\end{equation}
Absolute convergence follows from Cauchy--Schwarz and
\(\sum_{j<N\le m}q_jq_m\le1\). In particular \(\angavg{f(s,\cdot)}=0\).
The only pair with \(m-j=1\) is \((m,j)=(N,N-1)\), so centering gives
\(b_1=0\).

\section{Optimization over measurable sets}\label{sec:sets}

Put \(d=q_{N-1}=-p'(s)>0\). The radial slope at the disk boundary
determines both the gain from moving that boundary and the loss
incurred by replacing the optimal set by a measurable competitor.

\begin{lemma}\label{lem:level}
For a centered \(P\) with \(\delta(P)\) sufficiently small there is
a level \(\tau\) such that the set \(E_P=\{Q_P>\tau\}\) has area \(s\)
and is given in polar coordinates by
\begin{equation}\label{eq:boundary}
  0\le t<s+u(\theta),\qquad \angavg{u}=0,\qquad
  u(\theta)=d^{-1}f(s,\theta)+O(\rho^2)
\end{equation}
uniformly in \(\theta\). There are constants \(C_0,\beta>0\) independent
of \(P\) in this neighborhood such that
\begin{align}
  |E_P\sdiff D_s|&\le C_0\rho,\label{eq:setdistance}\\
  \int_{E_P}Q_P\dA-\int_E Q_P\dA
    &\ge\beta|E\sdiff E_P|^2 \qquad (|E|=s).\label{eq:setloss}
\end{align}
\end{lemma}

\begin{proof}
Choose \(0<\eta<s/2\) such that \(p'\le-3d/4\) on
\([s-\eta,s+\eta]\). For small \(\rho\), \eqref{eq:linear} and its
derivative estimate give \(\partial_t Q_P\le-d/2\) there. By strict
decrease of \(p\) and uniform approximation, there is a fixed \(a>0\)
such that
\[
  Q_P\ge p(s)+2a\quad(t\le s-\eta),\qquad
  Q_P\le p(s)-2a\quad(t\ge s+\eta).
\]
Thus every level in \([p(s)-a,p(s)+a]\) has exactly one crossing on
each ray. Its \(t\)-coordinate depends continuously on the angle and
the level, and decreases strictly with the level.

Choose \(H_0\) with \(\|Q_P-p\|_\infty\le H_0\rho\). For small
\(\rho\) the crossings at levels \(p(s)\pm H_0\rho\) bracket \(s\)
on every ray. Their angular mean, considered as a function of the level,
therefore takes the value \(s\) at some \(\tau\) between these levels.
When \(\rho=0\) take \(\tau=p(s)\). Writing the crossing as
\(s+u(\theta)\), we obtain \(\angavg{u}=0\) and \(\|u\|_\infty=O(\rho)\)
by the slope bound. Taylor expansion using \eqref{eq:linear} gives
\[
  \tau=p(s)-du(\theta)+f(s,\theta)+O(\rho^2).
\]
Averaging and using \eqref{eq:fourier} yields
\(\tau=p(s)+O(\rho^2)\), proving \eqref{eq:boundary}.
Also \(|E_P\sdiff D_s|=\angavg{|u|}\), giving \eqref{eq:setdistance}.

For \(0<v<a\), the region \(\{|Q_P-\tau|\le v\}\) lies in the same
annulus. Its \(t\)-length on any ray is at most \(4v/d\) by the slope
bound, so its area is at most \(4v/d\). Equal areas give
\[
  \int_{E_P}Q_P\dA-\int_E Q_P\dA
    =\int_{E\sdiff E_P}|Q_P-\tau|\dA .
\]
Write \(A_E=|E\sdiff E_P|\le2s\). If \(A_E>0\), take
\(v=\kappa A_E\) with \(\kappa=\min\{d/8,a/(4s)\}\). On at least
\(A_E/2\) of the symmetric difference we have \(|Q_P-\tau|>v\).
This gives \eqref{eq:setloss} with \(\beta=\kappa/2\), including
the trivial case \(A_E=0\).
\end{proof}

We can now compute the gain from optimizing the set. Since \(\angavg{u}=0\),
\begin{align}
  \int_{E_P}Q_P\dA-\int_{D_s}Q_P\dA
   &=\angavg{\int_s^{s+u(\theta)}(Q_P(t,\theta)-p(s))\,dt}\notag\\
   &=\angavg{f(s,\theta)u(\theta)-\tfrac d2u(\theta)^2}
        +O(\rho^3)\notag\\
   &=\frac{1}{2d}\angavg{f(s,\theta)^2}+O(\rho^3)\notag\\
   &=\frac1d\sum_{k\ge1}|b_k|^2+O(\rho^3).\label{eq:gain}
\end{align}
The integrals are oriented when \(u<0\). In the second line the
error in the integrand is bounded by
\(C((t-s)^2+\rho|t-s|+\rho^2)\), using \eqref{eq:linear} and
Taylor's formula for \(p\). Integration over an interval of length
\(O(\rho)\) gives the cubic error uniformly in all the matrix
coefficients of \(X\). The last two lines use \eqref{eq:boundary}
and Parseval's identity. In particular, no control of angular
derivatives of the perturbation enters the remainder.

\section{Coercivity and the global estimate}\label{sec:gap}

The loss in \eqref{eq:fixedloss} is diagonal in the entries of \(X\).
The gain in \eqref{eq:gain} couples only entries with the same
difference of indices. For \(j\in J_k\) put
\[
  D_{j,k}=L_j(s)-L_{j+k}(s)=\sum_{\ell=1}^k q_{j+\ell},
  \qquad
  H_k=\sum_{j\in J_k}\frac{q_jq_{j+k}}{D_{j,k}} .
\]
Weighted Cauchy--Schwarz in \eqref{eq:fourier} gives
\begin{equation}\label{eq:mode}
  |b_k|^2\le H_k\sum_{j\in J_k}D_{j,k}|x_{j+k,j}|^2 .
\end{equation}
For \(k=1\) one has \(H_1=d\), so the gain would cancel the entire
quadratic loss in this direction. The centering condition removes
precisely this entry.

\begin{lemma}\label{lem:gap}
There exists \(\gamma=\gamma(N,s)>0\) such that
\(H_k\le(1-\gamma)d\) for every \(k\ge2\).
\end{lemma}

\begin{proof}
Write \(r=N-1\), so that \(d=q_r\). The ratios
\(q_{i+1}/q_i=s/(i+1)\) strictly decrease. Comparing the products
of \(\ell\) consecutive ratios starting at \(j\) and \(j+k-\ell\)
gives
\[
  q_{j+\ell}q_{j+k-\ell}>q_jq_{j+k}\qquad(1\le\ell<k).
\]
For \(\ell=k\) there is equality. Hence for \(k\ge2\),
\begin{equation}\label{eq:reciprocal}
  \frac{D_{j,k}}{q_jq_{j+k}}
    >\sum_{\ell=1}^k\frac{1}{q_{j+k-\ell}}
    =\sum_{h=j}^{j+k-1}\frac{1}{q_h}.
\end{equation}
Set \(c=(r+1)/s\). The successive ratios of \(1/q_h\) are
\((h+1)/s\), so
\[
  \frac{1}{q_h}\ge\frac1d c^{h-r}\qquad(h\ge0).
\]
Indeed, going forward from \(r\) every ratio is at least \(c\), and
going backward we divide by ratios at most \(c\).
Substituting this bound into \eqref{eq:reciprocal}, taking reciprocals
and summing gives
\[
  H_k<d\,\frac{\sum_{j\in J_k}c^{r-j}}{\sum_{i=0}^{k-1}c^i}
       \le d .
\]
For the last inequality, the exponents \(r-j\) are distinct members
of \(\{0,\ldots,k-1\}\). Finally \(D_{j,k}\ge q_{j+1}\) implies
\[
  H_k\le\sum_{j=0}^{N-1}\frac{q_jq_{j+k}}{q_{j+1}}
       \longrightarrow0\qquad(k\to\infty).
\]
Thus the strict gap is uniform over \(k\ge2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Assume first that \(\delta(P)\) is sufficiently small and center the
pair by Lemma~\ref{lem:center}. Subtracting \eqref{eq:gain} from
\eqref{eq:fixedloss} and grouping the pairs \(j<N\le m\) by \(k=m-j\)
gives
\begin{align*}
  \defic(P,E_P)
    &=\sum_{k\ge2}\left(
      \sum_{j\in J_k}D_{j,k}|x_{j+k,j}|^2-\frac{|b_k|^2}{d}
        \right)+O(\rho^3)\\
    &\ge\gamma\sum_{k\ge2}\sum_{j\in J_k}
       D_{j,k}|x_{j+k,j}|^2-C_1\rho^3\\
    &\ge\gamma q_N(s)\rho^2-C_1\rho^3 .
\end{align*}
Here we used \(x_{N,N-1}=0\), \eqref{eq:mode} and
Lemma~\ref{lem:gap}. Every sum defining \(D_{j,k}\) contains \(q_N(s)\),
which gives the last bound. Since \(\rho\le\delta(P)\), there is
\(\delta_0>0\) such that whenever \(\delta(P)<\delta_0\),
Lemma~\ref{lem:level} yields
\begin{equation}\label{eq:local}
  \defic(P,E)\ge c_1\rho^2+\beta |E\sdiff E_P|^2,\qquad
  c_1=\tfrac12\gamma q_N(s)>0 .
\end{equation}
On the other hand, \eqref{eq:block}, \eqref{eq:setdistance} and the
triangle inequality imply
\[
  \|P-P_0\|_{\HS}^2+\frac{|E\sdiff D_s|^2}{s^2}
   \le \left(4+\frac{2C_0^2}{s^2}\right)\rho^2
       +\frac{2}{s^2}|E\sdiff E_P|^2 .
\]
In view of \eqref{eq:local} this proves \eqref{eq:joint} locally,
with a constant \(c_{\mathrm{loc}}>0\), upon undoing the translation.

By Proposition~\ref{prop:compact} there is \(\xi>0\) such that
\(\defic(P,E)<\xi\) implies \(\delta(P)<\delta_0\). Otherwise a
sequence with deficit tending to zero and distance at least
\(\delta_0\) would contradict the proposition. For
\(\defic(P,E)\ge\xi\) we may take \(a=0\), since the squared distance
of two rank-\(N\) projections is at most \(2N\) and
\(|E\sdiff D_s|\le2s\). Thus \eqref{eq:joint} holds with
\(c_*=\min\{c_{\mathrm{loc}},\xi/(2N+4)\}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given \(E\), take a maximizing projection in \eqref{eq:fan}.
Theorem~\ref{thm:joint} gives \eqref{eq:main} with \(c(N,s)=c_*(N,s)\).
If the deficit vanishes, the same theorem gives a center \(a\) with
\(P=P_a\) and \(|E\sdiff(a+D_s)|=0\). Conversely, every translated
disk attains \(M\) by \eqref{eq:covariance}.

For sharpness, move an annulus of area \(h\) across the circle
bounding \(D_s\). More precisely, for \(0<h<s/2\) take
\[
  E_h=D_{s-h}\cup(D_{s+h}\setminus D_s).
\]
Then \(|E_h|=s\) and \(|E_h\sdiff D_s|=2h\). Testing with \(P_0\) gives
\[
  0\le M-K_N(E_h)
   \le\int_0^h[p(s-v)-p(s+v)]\,dv
   \le h^2\sup_{[s/2,3s/2]}|p'| .
\]
For every \(a\in\CC\), at least half the outer annulus lies in
\(\{\operatorname{Re}(z\bar a)\le0\}\). There
\(|z-a|\ge|z|\ge\sqrt{s/\pi}\), so \(a+D_s\) misses at least
\(h/2\) of \(E_h\). Since the two sets have equal area, the symmetric
difference is at least \(h\). Consequently
\[
  \frac hs\le\alpha_s(E_h)\le\frac{2h}{s}.
\]
For each \(\sigma<2\) it follows that
\[
  \frac{K_N(D_s)-K_N(E_h)}{\alpha_s(E_h)^\sigma}
     =O_{N,s,\sigma}(h^{2-\sigma})\longrightarrow0
      \qquad(h\downarrow0).
\]
This proves optimality of the exponent.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

@misc{Abreu,
  author = {Abreu, Lu{\'\i}s Daniel},
  title = {The isoperimetric inequality for the {Ky Fan} norm},
  year = {2026},
  eprint = {2607.28376},
  archivePrefix = {arXiv},
  note = {\href{https://arxiv.org/abs/2607.28376}{arXiv:2607.28376}}
}

@article{DP,
  author = {De Palma, Giacomo},
  title = {The {Wehrl} entropy has {Gaussian} optimizers},
  journal = {Lett. Math. Phys.},
  volume = {108},
  number = {1},
  pages = {97--116},
  year = {2018},
  doi = {10.1007/s11005-017-0994-3}
}

@article{DPTG,
  author = {De Palma, Giacomo and Trevisan, Dario and Giovannetti, Vittorio},
  title = {Passive states optimize the output of bosonic {Gaussian} quantum channels},
  journal = {IEEE Trans. Inform. Theory},
  volume = {62},
  number = {5},
  pages = {2895--2906},
  year = {2016},
  doi = {10.1109/TIT.2016.2547426}
}

@article{GGRT,
  author = {G{\'o}mez, Jaime and Guerra, Andr{\'e} and Ramos, Jo{\~a}o P. G. and Tilli, Paolo},
  title = {Stability of the {Faber--Krahn} inequality for the short-time {Fourier} transform},
  journal = {Invent. Math.},
  volume = {236},
  number = {2},
  pages = {779--836},
  year = {2024},
  doi = {10.1007/s00222-024-01248-2}
}

@article{NRTradial,
  author = {Nicola, Fabio and Riccardi, Federico and Tilli, Paolo},
  title = {The isoperimetric inequality for partial sums of {Toeplitz} eigenvalues in the {Fock} space},
  journal = {SIAM J. Math. Anal.},
  volume = {58},
  number = {4},
  pages = {3898--3920},
  year = {2026},
  doi = {10.1137/25M1804662}
}

@misc{NRTexistence,
  author = {Nicola, Fabio and Riccardi, Federico and Tilli, Paolo},
  title = {On the existence of extremizers for the sum of eigenvalues of {Toeplitz} operators},
  year = {2026},
  eprint = {2607.20965},
  archivePrefix = {arXiv},
  note = {\href{https://arxiv.org/abs/2607.20965}{arXiv:2607.20965}}
}

@article{NT,
  author = {Nicola, Fabio and Tilli, Paolo},
  title = {The {Faber--Krahn} inequality for the short-time {Fourier} transform},
  journal = {Invent. Math.},
  volume = {230},
  number = {1},
  pages = {1--30},
  year = {2022},
  doi = {10.1007/s00222-022-01119-8}
}

@misc{Ramos,
  author = {Ramos, Jo{\~a}o P. G.},
  title = {Eigenfunctions, free boundaries, and time-frequency localization},
  year = {2026},
  eprint = {2607.21590},
  archivePrefix = {arXiv},
  note = {\href{https://arxiv.org/abs/2607.21590}{arXiv:2607.21590}}
}

@misc{Zhang,
  author = {Zhang, Yifan},
  title = {A perturbative two-eigenvalue {Faber--Krahn} problem for the {Gaussian} short-time {Fourier} transform},
  year = {2026},
  eprint = {2611.33401},
  archivePrefix = {arXiv},
  note = {\href{https://arxiv.org/abs/2611.33401}{arXiv:2611.33401}}
}
\end{document}